\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Frankl-completeness of linear set systems}}
\newcommand{\lead}[1]{\textbf{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\G}{\mathcal G}\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}\newcommand{\A}{\mathcal A}
\newcommand{\bb}{\beta_w}
\title{Frankl-completeness of linear set systems}
\author{Christopher D. Long}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A family of sets is Frankl-complete if every union-closed extension has a point of its support in at least half the members. We characterize Frankl-completeness for linear set systems by inequalities on the individual edges and their points. These inequalities give a polynomial-size linear program. For linear $k$-uniform systems, average degree at least $(2^{k-1}-1)/(k-1)$ suffices, and this threshold is exact for regular systems. Among linear triple systems on at most $n\ge3$ points, the maximum number of triples in a non-Frankl-complete system is $\lfloor4n/9\rfloor$.
\end{abstract}

A finite nonempty family $\G$ of nonempty finite sets on $S=\bigcup\G$ is \emph{linear} if two distinct members meet in at most one point. Its union-closed extensions may use a larger finite ground set. We abbreviate Frankl-complete to FC and call a point in at least half the members \emph{abundant}. A singleton generator forces its point to be abundant by adjoining it to each row which omits it. Henceforth every edge $e\in\G$ has size at least two.

Poonen~\cite{1} characterizes FC by common weights tested on union-closed families stable under union with the generators. Pulaj~\cite{2} develops a cutting-plane algorithm for these tests. Our criterion uses only the incidence list of a linear system. The construction below proves necessity and sufficiency directly.

\section{The local test}\label{sec:1}
Call $e\setminus\{v\}$ a \emph{petal} at $v\in e$. For $w\ge0$ on $S$ write $w(A)=\sum_{j\in A}w_j$, $D(t)=2^t-1$ and
\[
 \bb(v,e)=\min_{\varnothing\ne W\subseteq e\setminus\{v\}}
 \frac{w(W)}{D(|W|)},\qquad T_v(w)=\sum_{e\ni v}\bb(v,e).
\]
\begin{theorem}\label{th:1}
A linear system is FC if and only if there exists $w\ge0$ with $w(S)=1$ and
\begin{equation}\label{eq:1}
                 w_v\le T_v(w)\qquad(v\in S).
\end{equation}
For each fixed $w\ge0$ of sum one, \eqref{eq:1} is equivalent to
$2\sum_{X\in\F}w(X\cap S)\ge|\F|$ in every extension $\F$.
\end{theorem}

\lead{Necessary tests.} Fix $v$. For every $e\ni v$ choose a nonempty $W_e\subseteq e\setminus\{v\}$. These sets are disjoint. Take all subsets of $S$ omitting $v$, and all subsets containing $v$ that contain some full $W_e$. The resulting family $\B$ is union-closed and contains $\G$. Write $b_j(\B)=2|\{X\in\B:j\in X\}|-|\B|$. If $L$ counts the subsets of $S\setminus\{v\}$ avoiding every full $W_e$, then
\[
 b_v(\B)=-L,\qquad b_j(\B)=L/D(|W_e|)\ (j\in W_e),\qquad b_j(\B)=0\ \text{otherwise }(j\ne v).
\]
Indeed, the rows deleted from the cube contain $v$ and use independent proper subsets of the $W_e$. In a block of size $t$, there is one more proper subset omitting a given point than containing it. Thus testing $w\cdot b(\B)\ge0$ over all choices is exactly \eqref{eq:1}.

\lead{Why a common weight is necessary.} If \eqref{eq:1} is infeasible, the maximum over the weight simplex of the minimum scalar product with these finitely many rows is strictly negative by compactness. Finite minimax gives a convex combination of the rows $b(\B)/L$ strictly negative in every coordinate. Absorb each $1/L$ into its coefficient. By rational approximation and clearing denominators, take a list $\B_1,\ldots,\B_r$ whose unscaled balances sum to a strictly negative vector. Repeat the list until $r\ge2$ and the sum plus the balance of $\A$ is strictly negative, where $\A$ is the union closure of $\G$ with $\varnothing$ adjoined.

Take $r$ new points $T=\{t_1,\ldots,t_r\}$. Use the rows of $\A$, the rows $X\cup(T\setminus\{t_i\})$ for $X\in\B_i$, and all $X\cup T$ for $X\subseteq S$. This is union-closed since $\A\subseteq\B_i$ and distinct tags unite to $T$. The last group contributes zero balance on $S$. Every point of $S$ now occurs in fewer than half the rows, disproving FC.

\section{Sufficiency and recognition}\label{sec:2}
\lead{Charging missing points.} Suppose \eqref{eq:1} holds. Choose $0\le a_{v,e}\le\bb(v,e)$ with $\sum_{e\ni v}a_{v,e}=w_v$. In any extension $\F$, for a point $v\in S$, pair each row missing $v$ with the row obtained by adjoining $v$ whenever possible. An unpaired omission is a deficit and an unpaired occurrence is a credit. The difference between total credit and deficit weights is $2\sum_{X\in\F}w(X\cap S)-|\F|$.

For a deficit $(X,v)$ and each $e\ni v$, assign $a_{v,e}$ to an inclusion-minimal $Y\in\F$ satisfying
\[
                         X\cup\{v\}\subseteq Y\subseteq X\cup e .
\]
The upper endpoint is available by union closure. The difference $P=Y\setminus X$ contains $v$, lies in $e$ and has at least two points.

\lead{How much can one row receive?} Fix $Y$. On its points define $i\preceq j$ if every member of $\F$ contained in $Y$ and containing $i$ also contains $j$. This is a preorder. Identify mutually equivalent points. For any assignment to $Y$, the set $P$ is downward closed, since $X$ omits every $j\in P$. Moreover $v\preceq j$ for each $j\in P$. Otherwise a witnessing set united with $X$ would contradict minimality of $Y$.

Thus the class $C$ of $v$ is least in $P$ and minimal in the entire order. Let $R_C$ consist of points in $Y\cap S$ with $C$ as their unique minimal class below them. Then
\[
                 C\subseteq P\subseteq e\cap R_C .
\]
The $R_C$ are disjoint. Every $j\in R_C$ is a credit whenever some $i\in C$ differs from $j$, because deleting $j$ would leave $i$ without $j$. Put $b=|C|$. For fixed $v,e,Y$, each $P$ determines $X$ uniquely.

\lead{Case $b=1$.} For $C=\{v\}$ and $U=e\cap R_C$ there are at most $D(|U|-1)$ choices of $P$. If any assignment occurs, the amount received from this edge is at most $w(U\setminus\{v\})$ by the definition of $\bb$. Linearity makes these sets disjoint over edges through $v$, so the total is at most $w(R_C\setminus C)$.

\lead{Case $b\ge2$.} There is at most one edge $e$ containing $C$. Put $U=e\cap R_C$, $h=|U|$, and let $\pi$ be a cycle on $C$. Each $v\in C$ gives at most $2^{h-b}$ choices of $P$. Testing $U\setminus\{v\}$ and $\{\pi(v)\}$ separately gives
\[
  2^{h-1}a_{v,e}\le w(U)-w_v+w_{\pi(v)}.
\]
Summing over $v\in C$ bounds all assignments for $C$ by $b\,2^{1-b}w(U)\le w(R_C)$. The disjoint credit sets pay every deficit. This proves Theorem~\ref{th:1}.\qed

\subsection{A polynomial-size linear program}
Use $w,a\ge0$, $w(S)=1$ and $\sum_{e\ni v}a_{v,e}=w_v$. For each incidence $(v,e)$ and each $1\le t<|e|$, use separate variables $\lambda\in\mathbb R$ and $z_j\ge0$ for $j\in e\setminus\{v\}$. Require
\[
 z_j\ge\lambda-w_j,\qquad t\lambda-\sum_{j\in e\setminus\{v\}}z_j\ge D(t)a_{v,e}.
\]
For any $t$ points of the petal the second left side is bounded above by the sum of their weights. Equality for the $t$ smallest is attained at $\lambda$ equal to the $t$th smallest weight with $z_j=\max(0,\lambda-w_j)$. This encodes $a_{v,e}\le\bb(v,e)$ exactly, using $O(\sum_e |e|^3)$ variables and constraints with polynomial bit length.

\section{A bound in terms of the average degree}\label{sec:3}
\begin{theorem}\label{th:2}
Allow arbitrary intersections. Choose $c_e\ge0$ with $\sum_{e\supseteq\{i,j\}} c_e\le 1$ for each pair of distinct points. Then $\G$ is FC whenever
\begin{equation}\label{eq:2}
                  \sum_e c_e\frac{|e|(|e|-1)}{2^{|e|-1}-1}\ge |S|.
\end{equation}
For a linear $k$-uniform family take $c_e=1$. Average degree at least $D(k-1)/(k-1)$ suffices.
\end{theorem}

\lead{Proof.} The sufficiency argument above works with $a_{v,e}\le c_e\bb(v,e)$. For $b=1$ each $j\ne v$ pays at most $w_j\sum_{e\supseteq\{v,j\}}c_e$. For $b\ge2$ the estimate for each edge is multiplied by $c_e$, and $\sum_{e\supseteq C}c_e\le1$. Hence it suffices to find normalized $w\ge0$ with $w_v\le\sum_{e\ni v}c_e\bb(v,e)$.

If no such $w$ exists, finite minimax gives a probability mixture of rows
\[
        -\mathbf e_v+\sum_{e\ni v}\frac{c_e\mathbf 1_{W_e}}{D(|W_e|)}
\]
with strictly negative mean in every coordinate. Here $\mathbf e_v$ is the coordinate vector and each nonempty $W_e\subseteq e\setminus\{v\}$ can be chosen separately. Let $x_v$ be the total mass of rows centered at $v$. All $x_v>0$, since only these rows are negative there. Taking the scalar product of the mean with $y_j=1/x_j$ gives
\[
                   0>-|S|+\sum_e c_e\sum_{v\in e}\frac{\beta_y(v,e)}{y_v}.
\]
The following lemma contradicts \eqref{eq:2}.\qed

\begin{lemma} On an edge of size $K+1$ with positive weights $y_i$,
$\sum_i \beta_y(i,e)/y_i\ge K(K+1)/D(K)$.\end{lemma}

\lead{Proof.} Order the weights $y_1\le\cdots\le y_{K+1}$. Write $B_i=\beta_y(i,e)$, computed by minimizing the sum of the $t$ smallest weights excluding $i$, divided by $D(t)$. Let $s$ be the smallest minimizing size across all $i$. Put $q=s+1$ and $A=\sum_{i=1}^s y_i$. Then $B_q=A/D(s)$. Indeed, start with an index attaining size $s$. If it is at least $q$, excluding $q$ instead preserves the numerator at $s$ and cannot decrease it at larger sizes. Otherwise the numerator decreases by the same $y_q-y_i$ at every $t\ge s$, so the quotient decreases most at $s$. Smaller sizes cannot improve by definition of $s$.

For $i\le s$ the numerator at its minimizing size exceeds that for $q$ by $y_q-y_i$. Thus $B_i\ge B_q+(y_q-y_i)/D(K)$. Put $R=D(K)/D(s)$. Cauchy's inequality gives
\[
 D(K)\sum_i B_i/y_i\ge (RA+y_q)s^2/A+RA/y_q-s
                  \ge s^2R+2s\sqrt R-s.
\]
For $K=s$ this is $K(K+1)$. For $K=s+1$ and $s\ge3$ use $R>2$ and $s^2+(2\sqrt2-4)s-2>0$. For $s=2,K=3$ use $R=7/3$. When $K$ increases by one, $R$ more than doubles. The lower bound increases by at least $s^2R$, while $K(K+1)$ increases by $2(K+1)$. For $s\ge2$, $K\ge s+1$, we have $s^2R\ge s^2 2^{K-s}\ge2(K+1)$ (start at $K=s+1$ and double). For $s=1$, the base case $K=4$ gives $15+2\sqrt{15}-1>20$. Thereafter $R=2^K-1\ge 2(K+1)$, so the same induction applies.

It remains to treat $s=1$, $K=2,3$. Scale $y_1=1$, so $B_2=1$. Let $t$ minimize for $B_1$. If $t=1$, the first two terms give $y_2+1/y_2\ge2$. Otherwise $B_j\ge K/D(K)$ for $j\ge3$ since $u/D(u)$ decreases. Pairing the terms of $B_1$ with $B_j/y_j$ for $2\le j\le t+1$ gives
\[
 \sum_i B_i/y_i\ge \frac{2}{\sqrt{D(t)}}+2(t-1)\sqrt{\frac{K}{D(K)D(t)}}
 \ge \frac{K(K+1)}{D(K)}
\]
by substitution for $(K,t)=(2,2),(3,2),(3,3)$. This proves the lemma.\qed

\section{Consequences and examples}\label{sec:4}
\lead{Exact regular threshold.} For a linear $k$-uniform, $d$-regular system, $k\ge2$,
\[
             \G\ \text{is FC}\quad\Longleftrightarrow\quad
             d\ge\left\lceil\frac{2^{k-1}-1}{k-1}\right\rceil .
\]
Indeed, the uniform weight works above the threshold because $t/D(t)$ decreases. Conversely, in \eqref{eq:1} take each entire petal as a candidate in the minimum. Summing gives
\[
         1\le\frac{1}{D(k-1)}\sum_{v\in S}\sum_{e\ni v} w(e\setminus\{v\})
           =\frac{d(k-1)}{D(k-1)}.
\]
For a general linear $k$-uniform system, the same argument rules out FC if its maximum degree falls below the threshold. Theorem~\ref{th:2} gives a sufficient average degree condition. For $k=2,3,4,5,6,7,8$ the integer thresholds are $1,2,3,4,7,11,19$. The $k=2$ case is the classical two-set criterion. For $k=3$, Pulaj and Wood~\cite[Lemma~4.1]{3} prove that every regular triple system of degree at least two is FC, with arbitrary intersections. Their conclusion follows by counting triples and applying Pulaj's unrestricted extremal theorem~\cite{4}.

\subsection{Why the smaller subsets matter}
The whole-petal tests adjoin all singletons except the center to the generators. Pulaj~\cite[Section 5]{2} discusses their limitations. They can fail even for linear systems.

Take twelve four-sets meeting at a common point $v$ and otherwise disjoint. Give $v$ weight five and every other point weight one before normalization. The full-petal tests hold, since $12\cdot3/7\ge5$ at the center and $(5+2)/7=1$ elsewhere. Yet in each petal a point of maximum petal weight $M$ can test the other two petal points alone in \eqref{eq:1}. This forces $M\le2M/3$. All petal weights must vanish, and then so must the central weight. Hence the configuration is non-FC. This also follows from Liu's sunflower obstruction~\cite[Proposition~5.7]{7}, which applies to any number of disjoint petals of size at least three.

\subsection{An abundant point can disappear in an extension}
Take the ten edges of the complete graph $K_5$ as points and the five vertex stars as generators. This is a linear $4$-uniform system of degree two. Its distinct unions, including the empty union, are complements of edge sets of induced complete subgraphs. There are $2^5-5=27$ rows, and each point occurs in $27-2^3=19$ of them. The system nevertheless falls below the FC threshold of three.

For an explicit extension use one family $\B_i$ from Section~\ref{sec:1} for each of the ten centers, taking both full petals. Each has $2^{10}-2^3\cdot7^2=632$ rows. The balance is $-392$ at the center, $56$ at the six adjacent edges, and zero elsewhere. Use the ten distinct tags of Section 1. This gives $27+10\cdot632+2^{10}=7371$ rows. At every original point the balance is $11-392+6\cdot56=-45$, so its frequency is $3663/7371$. Each new point occurs in $9\cdot632+1024=6712$ members. This witnesses failure of FC while satisfying Frankl's conjecture.

\section{The extremal number for linear triples}\label{sec:5}
For a system of distinct triples its \emph{intersection graph} has the triples as vertices. Two vertices are adjacent when their triples intersect. A single vertex counts as a path. In a linear system every adjacent pair meets in one point.

\begin{theorem}\label{th:3}
A linear triple system is non-FC if and only if every component of its intersection graph is a path on at most four vertices. Consequently, the largest non-FC linear triple system on at most $n\ge3$ points has $\lfloor4n/9\rfloor$ triples.
\end{theorem}

\lead{Proof.} An FC subsystem forces the whole system to be FC. On a triple whose other two points have weights $u,v$, the contribution in \eqref{eq:1} is $\min\{u,v,(u+v)/3\}$. We give unnormalized weights throughout.

Three triples through a common point are FC by Vaughan~\cite{6}. In the linear case \eqref{eq:1} proves this directly. Give the common point weight two and the other six points weight one. Thus assume no point occurs in more than two triples. In a shortest cycle, the adjacent intersections are distinct and there are no chords. Give the shared points weight two and the private point of each triple weight one. At a shared point each of its two triples contributes one, and each private point receives at least one from its triple.

In a forest, a vertex of degree at least three has three pairwise disjoint neighbors. On these four triples give the three central points weight two and all other points weight one. Each central point receives $4/3+2/3$, and each private point receives one. Thus the remaining components are paths. On five successive triples give the four intersections weights $4,5,5,4$ in order. Give the two private points at each end weight two and the private point of each internal triple weight three. At the first two intersections the sums are $4/3+8/3=4$ and $7/3+8/3=5$. Reversal handles the other two, and direct substitution verifies the private points.

Conversely, for a four-vertex path suppose a feasible weight exists. Average it over reversal and over swaps of the two private points at either end. This preserves the linear inequalities defining \eqref{eq:1}. Write $x,z,x$ for the intersection weights, $u$ for each outer private weight and $y$ for the inner private weights. Testing the whole petals yields
\[
 u\le x/2,\qquad y\le(x+z)/3,\qquad
 3x\le2u+z+y,\qquad 3z\le2(x+y).
\]
Hence $5x/4\le z\le8x/7$. All weights vanish, a contradiction. Every shorter path embeds as a subsystem and so is also non-FC. In a system with disjoint components, a feasible weight of total one would restrict to positive total weight on at least one component. Normalizing that restriction would certify the component by \eqref{eq:1}.

A path of $r$ triples uses $2r+1$ points. Consequently $m$ non-FC triples require at least $2m+\lceil m/4\rceil=\lceil9m/4\rceil$ points. Paths grouped in fours with one possible shorter path attain that number.\qed

For triples with arbitrary intersections the corresponding maximum is $\lfloor n/2\rfloor$ for $n\ge4$, as conjectured by Morris~\cite{5} and proved by Pulaj~\cite[Corollary~12]{4}. A companion manuscript~\cite{8} treats unrestricted triple systems, including sharp frequencies on the support. The proof here derives the linear case from the local inequalities alone.

\medskip\lead{Reproducibility.} The \href{https://github.com/long-mathematics/frankl-union-closed-sets/blob/6f4bceac318009fbe9ce4bc460463527a0ed7226/generators/completeness/verify.py}{verification script} checks the finite examples with integers and rational numbers. Section~2 develops the project's \href{https://github.com/long-mathematics/frankl-union-closed-sets/blob/6f4bceac318009fbe9ce4bc460463527a0ed7226/generators/two-laws/core.md}{weighted certificate for union-closed extensions}.

\medskip\lead{AI use and human review.} The text was primarily generated with OpenAI Codex. The contributor reports having checked and understood all parts of the work.
\end{document}